\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Sharp k-Wise Independence Threshold for Coupon Collection and Column-Sampling Transitions in Prime Legendre Panels},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{thmlet}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{remark}{Remark}
\newtheorem{example}{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\ind}{\mathbf 1}

\newcommand{\sgn}{\{\pm1\}}

\newcommand{\eps}{\varepsilon}

\newcommand{\HH}{\mathcal H}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\tv}{d_{\mathrm{TV}}}

\newcommand{\cL}{\mathcal L}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Unif}{\operatorname{Unif}}

\newcommand{\calO}{\mathcal O}

\newcommand{\calF}{\mathcal F}

\title[The \texorpdfstring{$k$}{k}-Wise Independence Threshold for Coupon Collection]{The Sharp \texorpdfstring{$k$}{k}-Wise Independence Threshold for Coupon Collection and Column-Sampling Transitions in Prime Legendre Panels}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
We establish sharp thresholds for both limited-independence coupon collection and column-sampling observability in prime Legendre-symbol panels. For general $k$-wise uniform draws on an alphabet of size $n$ at time $T=\lfloor n(\log n+x)\rfloor$, the universal Poisson--Gumbel law holds if and only if $k/\log n\to\infty$, with quantitative worst-case coverage error $\exp(-\Theta_x(r\log r))$ for $r=k/\log n\le n^{1/250}$ realized by bounded-density perturbations that preserve all normalized positive visit levels; matching results are proved for arbitrary deterministic prefixes, adaptive sign-query budgets $B=2^{\log n+O(\sqrt{\log n})}$, and the Tribes function. For prime panels with pool size $P=h^{1/a+o(1)}$ ($0<a<1/2$), observing $s$ random columns ($M=2^s$) exhibits three sharp transitions: detectable total variation $2\Phi(\sqrt t/2)-1$ at $M\asymp P/h$, maximal explained variance $u(1-e^{-1/u})$ at $M\asymp P$ (and exact conditional residual coverage variance fraction $1-e^{-1}\approx 63.2\%$ given the prefix at $M\sim P$), and unique panel recovery $e^{-v}$ at $M\asymp hP$. Finally, a positive-rate deletion criterion isolates the remaining open prime-table limit.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
Suppose there are $n=2^h$ possible sign patterns and about $n\log n$ prime columns. We want the probability that every pattern has appeared. There are two separate questions about evidence from a few columns. Can we tell their joint distribution from independent signs? Can we use them to predict coverage?

\begin{remark}[Overview of prime-table transitions]
For a uniformly sampled set of $s$ positions, put $M=2^s$ and let $P$ be the number of available row primes. The first transition occurs at $M\asymp P/h$. At that scale the sample explains at most order $1/h$ of the variance of \emph{any} preassigned statistic of the panel, including the indicator of full coverage. The sharp upper envelope for explained variance becomes positive at $M\asymp P$.
\end{remark}

We determine both limiting curves. Positions are disclosed to the observer. The row primes are sampled without replacement. The list of prime columns and the event of complete coverage stay unchanged.

\subsection*{What exact independence would buy}
For general uniform coupons, the usual Poisson and Gumbel conclusions hold for every $k$-wise independent source exactly when $k/\log n\to\infty$. At each fixed multiple of $\log n$ we construct sources that pass every such test and give a different limiting probability of coverage. We compute their full limiting count law and match the order of the logarithm of the worst error for growing $k$.

\subsection*{Scope and status}
These results separate local tests from the law of the last missing word. They leave the Poisson and Gumbel claims for the original prime table open. The final sections give a criterion involving only its visit counts, and finite checks that can be replayed independently.

All logarithms are natural unless a base is displayed.

\section{Column-sampling transitions in prime Legendre panels}\label{sec:part1}
Let $h\to\infty$, $Y=h^{1/a+o(1)}$ for fixed $0<a<1/2$, and sample an ordered panel $R=(p_1,\ldots,p_h)$ uniformly without replacement from the $P$ primes in $(Y,2Y]$. Thus $h=P^{a+o(1)}$. This includes $Y=h^3$. Take the increasing primes $\ell_j\equiv17\bmod 32$ outside that interval. Put
\[
 n=2^h,\quad L=\log n,\quad T=\lfloor n(L+x)\rfloor,\quad \lambda=e^{-x},
 \qquad w_j=\big((\ell_j/p_i)\big)_{i\le h},
\]
using Legendre symbols and fixed real $x$. Let $N_y=\#\{j\le T:w_j=y\}$, $U=\#\{y:N_y=0\}$, and $T_*$ be the first time with full coverage.

Choose an ordered sample $J$ of $s$ distinct indices uniformly from $[T]$, independently of $R$. Write $B_J$ for the resulting $h$ by $s$ sign matrix, $M=2^s$, and $\calO=(J,B_J)$. Use $\tv$ for total variation, half the sum of absolute differences for discrete laws, and $\Phi$ for the standard normal distribution function.

\begin{thmlet}\label{thm:A}
If $hM/P\to t\in[0,\infty]$, then in probability over $J$,
\[
 \tv\big(\cL(B_J\mid J),\Unif(\sgn^{h\times s})\big)
           \ \longrightarrow\ 2\Phi(\sqrt t/2)-1.                  \tag{1}
\]
At $t=\infty$ the right side is one. The mean has the same limit.
\end{thmlet}

\begin{thmlet}[Maximum explained variance]\label{thm:B}
For $1\le s\le T$, take the supremum over all nonconstant real statistics $F=F(R)$ chosen before $J$ is drawn. Then
\[
 \sup_F\frac{\Var(\E[F\mid\calO])}{\Var F}
  =(1+o(1))\frac{M(1-(1-1/M)^P)-1}{P-1}.                          \tag{2}
\]
This holds along arbitrary sequences, including $M=o(P)$. In the latter range the answer is asymptotic to $(M-1)/P$. At $M/P\to u>0$ the limit is $u(1-e^{-1/u})$, with limit one at $u=\infty$.
\end{thmlet}

\subsection{The arithmetic input}\label{sec:arith}
For each pool prime $p$, its observed signs form a label $b_J(p)$ in an alphabet of size $M$. The joint behavior of a fixed number of these labels drives both results.

\begin{lemma}\label{lem:1}
If $s=O(\log P)$, for any fixed $r,A>0$ with $r$ integral and any $r$ distinct pool primes, their labels, under random $J$, have total variation distance $O_{r,A}(P^{-A})$ from $r$ independent uniform labels. The bound is uniform in the primes, for a fixed growth bound on $s$.
\end{lemma}

\begin{proof}
Set $X=\ell_T$. The prime number theorem in the fixed progression gives $\log X\sim h\log 2$. For the chosen rows use modulus
\[
                        q=32\prod_{i=1}^r p_i\le(\log X)^{C(r,a)}.
\]
The Siegel--Walfisz theorem gives the same main term in every reduced residue class, with error $O_B(X/(\log X)^B)$ for arbitrarily large fixed $B$. Condition on the class $17$ modulo 32. By the Chinese remainder theorem each sign pattern has the same number of reduced classes. The sum of the errors, divided by $T$, is smaller than any fixed inverse power of $P$ by increasing $B$. Removing the primes in $(Y,2Y]$ costs at most $P/T$.

This proves the assertion for one index. Drawing $s$ indices with replacement adds at most a factor $s$ to the distance by coupling. The chance of duplicate indices is at most $\binom{s}{2}/T$. This proves the lemma.
\end{proof}

\medskip\noindent\textbf{Usage.}\ 
Products involving a fixed number of pool primes can now be averaged as if those primes had independent uniform labels. We allow a polynomial number of summands and polynomial weights by increasing $A$. The lemma says nothing by itself about the simultaneous distribution of the labels on the whole pool.

A useful distinction is that $r$ here counts rows. It stays fixed even when $s$ grows with $h$. No theorem about primes in progressions modulo the product of all $h$ row primes is needed.

\subsection{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
For fixed $J$ let $D_v$ be the number of pool primes with label $v$, and write $\delta_v=MD_v/P-1$. Denote averaging over a uniform label by $\langle\cdot\rangle$. Put $V=\langle\delta^2\rangle$, $W=\langle\delta^4\rangle$ and $\mu=P/M$. For $s=O(\log P)$, up to $O_A(P^{-A})$ additive errors, Lemma 1 gives
\[
  \E_J V=(M-1)/P,\qquad
  \Var_J V\le 2M/P^2,\qquad
  \E_J W\le 3/\mu^2+1/\mu^3.                                     \tag{3}
\]
Indeed $V=(M/P^2)\sum_v D_v^2-1$. Under independent labels, indicators of agreement on distinct unordered pairs are pairwise independent, including pairs sharing one prime. This gives the variance bound. Each $D_v$ then has binomial law of mean $\mu$, with fourth central moment at most $3\mu^2+\mu$. All expansions use at most four distinct primes.

\medskip\noindent\textbf{The likelihood ratio.}\ 
Replacing the sampled row primes by draws with replacement costs at most $\binom h2/P=o(1)$ in total variation, uniformly in $J$. Given $J$, the likelihood ratio against $h$ independent uniform labels $v_i$ is then
\[
                        Z=\prod_{i=1}^h(1+\delta_{v_i}).
\]
When $hM/P\to t<\infty$, (3) gives $hV\to t$ and $hW\to0$ in probability. Work along any deterministic sequence of samples having these two limits. Under uniform labels, $\sum_i\delta_{v_i}$ converges to $N(0,t)$ by Lindeberg's theorem when $t>0$ and to zero in probability when $t=0$. Also $\sum_i\delta_{v_i}^2\to t$ in probability, since its variance is at most $hW$.

The maximum absolute deviation tends to zero by the fourth moment bound. Taylor expansion thus gives $\log Z\Rightarrow N(-t/2,t)$, with the event $Z=0$ negligible. Taking the expectation of the bounded function $(1-Z)_+$ gives (1) by a normal integral. The subsequence principle transfers this to random $J$.

To finish (1) at infinity, keep only the first $\lceil\log_2(KP/h)\rceil$ observations for a fixed $K>0$. Along subsequences the new ratio has limits in $[K,2K]$. Total variation cannot increase by projection, so let $K\to\infty$. Boundedness gives convergence of the means.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:proofB}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
\medskip\noindent\textbf{A single random partition.}\ With uniform measure on the pool, let $Q_J$ be the orthogonal projection averaging functions within each label class. Its entries are
\[
         Q_J(p,q)=\frac{\ind_{\{b_J(p)=b_J(q)\}}}{D_{b_J(p)}}.
\]
Write $\Pi$ for the projection onto constants. Under an auxiliary assignment of independent uniform labels, the mean projection $Q^0$ commutes with every permutation. Its trace is the expected number of occupied classes. Hence
\[
 Q^0=\Pi+\rho(I-\Pi),\qquad
 \rho=\frac{M(1-(1-1/M)^P)-1}{P-1}.                             \tag{4}
\]
We claim for $1\le s=O(\log P)$ that
\[
                  \|\E_J Q_J-Q^0\|_{2\to2}=o(\rho).              \tag{5}
\]
It suffices to bound the maximum absolute row sum by symmetry.

\medskip\noindent\textbf{Bounded mean class size.}\ 
First let $\mu=P/M\to m\in[0,\infty)$. Fix $p$, or fix distinct $p,q$ and condition on their labels agreeing. In these two cases the class size is $b+H$ with $b=1,2$ respectively. For any fixed $j$, the factorial moments of $H$ agree with those of $\Bin(P-b,1/M)$ up to $O_A(P^{-A})$, uniformly. This follows by expanding over $j$ more primes in Lemma 1. In the conditional case division by the agreement probability costs only $O(M)$.

Thus $H\Rightarrow\Pois(m)$ in both experiments by factorial moments. The expectations of $1/(b+H)$ differ from the auxiliary values by $o(1)$ uniformly, by taking subsequences. Off the diagonal this is multiplied by $1/M$ up to negligible error. The row sum is $o(1)(1+\mu)=o(\rho)$.

Suppose $\mu\to\infty$ and write $D=b+H$ as in Section~\ref{sec:proofB}. For each fixed even $j\ge2$,
\[
                     \E |D-\mu|^j=O_j(\mu^{j/2}).
\]
For the binomial model this follows by expanding the centered sum and discarding singleton factors. The mean shift is bounded by two. The fixed moment comparisons above transfer the estimate to the actual labels.

On $|D-\mu|\le\mu/2$, expand $1/D$ about $\mu$ through degree three. The expected absolute remainder is $O(\E(D-\mu)^4/\mu^5)=O(\mu^{-3})$. On the complement, $1/D\le1$ and the eighth moment gives $O(\mu^{-4})$ for the expectation of the reciprocal and of the absolute polynomial restricted there. The polynomial expectations in the two models agree up to $O_A(P^{-A})$. The row sum of errors is therefore $O((1+\mu)\mu^{-3})+O(P^{-3})=o(\rho)$, since $\rho\sim(M-1)/P$. This proves (5).

\medskip\noindent\textbf{Independent draws of row primes.}\ 
For the moment give the $h$ row primes the product measure. For each $J$, the projection conditional on all observed labels is $Q_J^{\otimes h}$. Split the space orthogonally into tensor products of constant and mean-zero factors. Every such subspace is invariant under these projections. On a nonconstant subspace, choose one of its mean-zero factors $i$. In positive semidefinite order,
\[
        0\le Q_J^{\otimes h}\le I\otimes\cdots\otimes Q_J^{(i)}
                                            \otimes\cdots\otimes I.
\]
Averaging and applying (5) on factor $i$ shows that for every centered function $G$ of the independent draws,
\[
             \E_J\|Q_J^{\otimes h}G\|_2^2\le(\rho+o(\rho))\|G\|_2^2.       \tag{6}
\]
The shared random sample $J$ creates no factor of $h$ in this bound. A direct replacement coupling would give an additive error that could exceed the quantity being estimated.

Let $A$ be the event of distinct primes under the product law, $\pi=\PP(A)$, and $d=\PP(A\mid\calO)$. For a statistic $F$ centered under the distinct law, extend by zero on $A^c$ to give $G$. Then $\E G=0$, $\E G^2=\pi\E_A F^2$, and
\[
  \E_A[(\E_A[F\mid\calO])^2]
                =\frac1\pi\E\left[\frac{\E[G\mid\calO]^2}{d}\ind_{d>0}\right].
\]
Here and below a zero denominator on a null contribution is assigned value zero. We prove that for some $\eta=o(1)$,
\[
        \sup_{\text{distinct }R}\PP_J(d<1-\eta\mid R)=o(\rho).     \tag{7}
\]
On that exceptional set conditional Cauchy--Schwarz bounds the fraction by $\E[G^2\mid\calO]$. Equation (7) then bounds its contribution after division by $\pi$ by $o(\rho)\E_A F^2$. Elsewhere use (6) and $(1-\eta)^{-1}=1+o(1)$.

\medskip\noindent\textbf{Proof of~(7).}\ 
Set $\gamma=(1-2a)/5>0$, so $h^2/P\le P^{-4\gamma}$ eventually. For $\mu\le P^\gamma$, $d=1$ unless two observed labels agree. For a fixed distinct panel this has probability $O(h^2/M)=O(P^{-3\gamma})=o(\rho)$ by Lemma 1.

Otherwise $\mu>P^\gamma$. With failure probability $O_B(P^{-B})$ for each fixed $B$, every label has $D_v\ge\mu/2$. Apply the even moment argument above to each fixed label count and take a union bound. Let $C$ count the equal-label pairs within the fixed panel. On this good event, $1-d\le2C/\mu$ by a union bound for independent draws inside each label class. For each fixed $r$,
\[
           \E_J C^r\ll_r\sum_{j=1}^r(h^2/M)^j+O_B(P^{-B}).       \tag{8}
\]
Indeed the graph of $r$ comparisons with $v$ vertices and $c$ nontrivial components requires $j=v-c$ equalities along a spanning forest. It has $v\le2j$, at most $O_r(h^{2j})$ embeddings and probability $M^{-j}$ up to negligible error.

Divide (8) by $\mu^r$. Each term becomes $(h^2/P)^j\mu^{j-r}\le P^{-\gamma r}$. Markov's inequality with $\eta=P^{-\gamma/2}$ and a sufficiently large fixed $r$ proves (7), even with error $o(1/P)$. This establishes the upper bound in (2) for $s=O(\log P)$.

For the lower bound take $F=f(p_1)$ for any mean-zero unit vector $f$ on the pool in uniform $L^2$. Given the observed labels and distinctness, the first prime is uniform within its class by permutation symmetry. Its explained variance is precisely $\langle f,(\E_J Q_J)f\rangle$. Now use (5). For $s> \lceil 2\log_2 P\rceil$ retain just that many observations to get the lower bound $1-o(1)$. The upper bound one is automatic. This completes Theorem B.

\end{proof}

\subsection{Consequences for coverage}\label{sec:covcons}

Put $c_h=\PP(U=0)$ in the original prime model. Equations (1) and (2) imply
\[
   \E\big|\PP(U=0\mid\calO)-c_h\big|^2
       \le (1+o(1))\rho\,c_h(1-c_h).                              \tag{9}
\]
The bound holds equally for $\{U=j\}$ or any fixed event about the ordered panel. Neither the size of $c_h$ nor a moment bound for $U$ is assumed.

\begin{example}
At $Y=h^3$ choose $s=\lfloor(5/2)\log_2 h\rfloor$. Then $P\sim h^3/(3\log h)$, so $hM/P\to\infty$ while $M/P\to0$. The sampled sign matrix has total variation distance tending to one from independent signs. Its effect on the predicted probability of full coverage tends to zero in mean square.
\end{example}

The supremum in (2) is attained asymptotically by a statistic of one row. We have an upper bound for the coverage indicator. We do not infer that coverage itself becomes predictable at $M\asymp P$.

\subsection{Panel recovery transition}\label{sec:recovery}
There is a later transition at which the entire ordered panel can be inferred from the public table and the observed positions. This gives another bound on what any statistic can require. Let $S$ denote the number of ordered distinct panels consistent with the observations.

\begin{thmlet}\label{thm:C}
If $hP/M\to v\in[0,\infty)$, then
\[
           S\Rightarrow 2^Z,\qquad Z\sim\Pois(v).
\]
The probability of a unique panel tends to $e^{-v}$. The largest possible probability of choosing the correct panel from the observations tends to $e^{-v/2}$. Both probabilities tend to zero when $hP/M\to\infty$.
\end{thmlet}

\begin{proof}
Take $0<v<\infty$ and fix a distinct panel. Count the equal-label pairs between one panel prime and one prime outside the panel. Call this count $W$. By Lemma 1 the contribution of matchings to the $r$th factorial moment for each fixed $r$ is
\[
             (h)_r(P-h)_r M^{-r}+o(1)\to v^r,
\]
where $(a)_r=a(a-1)\cdots(a-r+1)$. For any other simple bipartite graph, a connected component with $i$ inside and $j$ outside vertices contributes a factor bounded by a constant times
\[
             h^iP^j M^{-(i+j-1)}\ll_{r,v} h^{1-j}P^{1-i}.
\]
It tends to zero unless $i=j=1$. The errors sum to $o(1)$ since $r$ is fixed. Thus $W\Rightarrow\Pois(v)$. The same bounds for two incident edges, and $O(h^2/M)$ for internal pairs, show that with probability tending to one, every observed label belongs to exactly one panel row and has at most one outside match. Then $S=2^W$.

The prior is uniform and the observation is deterministic given $R,J$, so the best success probability is $\E(1/S)$. This proves both formulas. Conditioning on any panel gives the same asymptotic bounds. For $v=0$ or $\infty$ use monotonicity in the number of positions and compare with finite ratios in $[K,2K]$, sending $K$ to zero or infinity. The rounded sample sizes always permit this comparison.
\end{proof}

\section{The sharp \texorpdfstring{$k$}{k}-wise independence threshold for coupon collection}\label{sec:part2}
Now let the alphabet have any size $n\to\infty$ and retain $L,T,\lambda$ from Section~\ref{sec:part1}. A source $X_1,X_2,\ldots$ is $k$-wise uniform if every set of at most $k$ distinct positions has independent uniform entries. Write $\HH$ for the set of labels absent through $T$, and $U=|\HH|$. Subscript $0$ denotes independent uniform draws. We quantify over all such sources, with $k=k(n)\ge1$.

\begin{thmlet}\label{thm:D}
The following conditions are equivalent.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}
\item $k/\log n\to\infty$.
\item For every source, $\tv(\cL(\HH),\cL_0(\HH))\to0$.
\item For every source, $U\Rightarrow\Pois(\lambda)$.
\item For every source, $\PP(U=0)\to\exp(-\lambda)$.
\end{enumerate}
This holds at any one fixed real $x$. Consequently the same threshold is necessary and sufficient for all such sources to have $T_*/n-\log n$ converge to the standard Gumbel law.
\end{thmlet}

\medskip\noindent\textbf{Quantitative version.}\ 
Let $\Delta$ be the supremum of $|\PP(U=0)-\PP_0(U=0)|$ and $\Delta_{\rm set}$ the supremum of the distance in condition 2. For $r=k/L$ sufficiently large in terms of $x$ and $r\le n^{1/250}$, constants depending at most on $x$ give
\[
             e^{-C_xr\log r}\le\Delta\le\Delta_{\rm set}
                                            \le e^{-c_xr\log r}. \tag{10}
\]
The counterexamples have density at most two relative to independent draws. For $n=2^h$ their first $h-1$ rows have the exact independent law. Even after seeing all those rows, any adaptive test reading at most $k$ entries in the last row sees independent fair signs. Nevertheless the limit in condition 4 can change by a fixed amount.

\subsection{Sufficiency and late-arrival records}\label{sec:suff}
For any $j$ distinct labels, the probability of missing them all differs from the independent value $(1-j/n)^T$ by at most
\[
       b_j=\binom{T}{k}(j/n)^k\le(ejT/(kn))^k,\qquad k\le T.      \tag{11}
\]
Indeed the two consecutive Bonferroni bounds of orders $k-1,k$ for no hits agree between the two laws. Their difference is the displayed term. For $k\ge T$ the entire experiment is independent.

\medskip\noindent\textbf{A useful truncation bound.}\ 
For random subsets $H,H'$ of a finite set put
$e_j=\sum_{|A|=j}|\PP(A\subset H)-\PP(A\subset H')|$, with $\subset$ allowing equality. For any positive integer $q$,
\[
 2\tv(\cL(H),\cL(H'))
 \le \sum_{j=1}^q 2^j e_j+2^{q+1}\E\binom{|H'|}{q}.                \tag{12}
\]
To see this, expand $\prod_{i\in H}z_i$ in factors $1+(z_i-1)$ in a fixed order. Stop each branch when it has selected $q$ differences. Unexpanded factors there are monomials, so that branch has sum of absolute coefficients at most $2^q$. There are $\binom{|H|}{q}$ such branches. Terms of order $j<q$ cost $2^j e_j$ after subtraction. For the remainder use $\E\binom{|H|}{q}\le e_q+\E\binom{|H'|}{q}$. The coefficients in the original polynomials are the probabilities of individual sets.

\medskip\noindent\textbf{Applying the bound.}\ 
Take $q=\lfloor k/(16L)\rfloor$ for $k/L$ large. Since $T/n\le2L$, (11) gives $b_j\le(e/8)^k$ for $j\le q$. The first sum is bounded by $q(2n)^q(e/8)^k\le e^{-k/2}$ eventually. The second term is at most
\[
              2^{q+1}\binom nq(1-q/n)^T\le 2(2\lambda e^{1/n})^q/q!.
\]
This proves the upper bound in (10) and sufficiency whenever $k/L\to\infty$. Under independent draws $\E_0(U)_j=(n)_j(1-j/n)^T\to\lambda^j$ for every fixed $j$, proving the Poisson limit and the forward implications.

The upper bound gives a statement about the entire end of the experiment. Record the identity of every coupon missing through $T$ together with the position of its first subsequent appearance, allowing infinity. These data determine the missing set at every later time.

\begin{corollary}\label{cor:times}
If $k/L\to\infty$, the joint record has total variation distance $o(1)$ from the independent record, uniformly over the sources.
\end{corollary}

\begin{proof}
First censor at $2T$, giving a special mark to any later arrival. Treat the record as a subset of the pairs (label, mark). In (12) take $q$ fixed. A prescribed set of $j\le q$ pairs has probability zero under both laws if a label has conflicting marks or if two labels have the same finite position.

Otherwise suppose $\ell$ positions are prescribed hits. These have probability $n^{-\ell}$ under either law. Conditional on them the other positions are $(k-\ell)$-wise uniform, taking $k\le 2T$ by truncation. Each of those positions must avoid a particular set of at most $j$ labels. Bonferroni therefore bounds the absolute difference in the two inclusion probabilities by
\[
   n^{-\ell}\binom{2T}{k-\ell}(j/n)^{k-\ell}=n^{-\ell}o(n^{-A})
\]
for every fixed $A$, uniformly for $j\le q$. If $k\ge 2T$ equality of the censored laws is immediate. Summing costs at most $n^j(1+T/n)^j$ after accounting for the hit weights. Thus every $e_j=o(1)$. The record size is $U$, so the last term of (12) is bounded as in Section~\ref{sec:suff}. Send $q$ to infinity after taking the limit in $n$.

Finally the expected number of censored marks is at most $n(1-1/n)^{2T}+o(1)=o(1)$ by (11) at time $2T$, with the same conclusion for the independent record. Removing censoring costs $o(1)$.
\end{proof}

The proof never asks for closeness of the full sequence of draws. It asks for avoidance estimates with enough precision to sum over fixed numbers of labels and arrival times.

\subsection{Hypercontractivity and bounded orthogonal perturbations}\label{sec:lem2}
Take independent fair signs on disjoint blocks. Let $A_i$ be a bad event depending only on block $i$, with $p_i=\PP_0(A_i)\le1/2$. Let $f$ indicate that no block is bad and $\theta=\E_0 f$. Degrees refer to multilinear polynomials of the signs.

\begin{lemma}\label{lem:2}
For every integer $d\ge0$ there is a function $D$ such that $|D|\le1$, $\E_0[DP]=0$ for every polynomial $P$ of degree at most $d$, and
\[
  \|D-(f-\theta)\|_\infty\le 2\delta,\qquad
  \delta=3^{3d/2}\Big(\exp\big(4\textstyle\sum_i p_i^{3/2}\big)-1\Big)^{1/2}.
                                                                    \tag{13}
\]
In particular $\E_0[fD]\ge\theta(1-\theta)-2\delta$.
\end{lemma}
\begin{proof}

\medskip\noindent\textbf{Hypercontractivity on the cube.}\ 
Let $T_\alpha$ multiply the coefficient of $\prod_{j\in S}x_j$ in the orthonormal sign basis by $\alpha^{|S|}$. For $\alpha=1/\sqrt3$,
\[
               \|T_\alpha u\|_4\le\|u\|_2,\qquad
               \|T_\alpha u\|_2\le\|u\|_{4/3}.                    \tag{14}
\]
For the first inequality induct on the number of signs. Write $u=a+x b$ in the final sign and $A=T_\alpha a$, $B=T_\alpha b$ on the rest. The fourth moment after smoothing is $\E(A^4+2A^2B^2+B^4/9)$. By Cauchy--Schwarz and induction this is at most $(\|a\|_2^2+\|b\|_2^2)^2$. The second assertion follows by self-adjointness and duality.

For a polynomial $P$ of degree at most $d$, apply (14) to the inverse multiplier on its coefficients to get $\|P\|_4\le3^{d/2}\|P\|_2$. Interpolation gives $\|P\|_2\le\|P\|_1^{1/3}\|P\|_4^{2/3}$, hence
\[
                              \|P\|_2\le3^d\|P\|_1.                \tag{15}
\]

By (14), $\|T_\alpha\ind_{A_i}\|_2^2\le p_i^{3/2}$. The constant coefficient of $1-\ind_{A_i}$ is $1-p_i$ and its other coefficients are the negatives of those of $\ind_{A_i}$. The multiplier respects products on separate blocks. Consequently
\[
\begin{aligned}
 \|T_\alpha(f-\theta)\|_2^2
  &\le \prod_i\big((1-p_i)^2+p_i^{3/2}\big)-\theta^2\\
  &\le\theta^2\left(\exp\big(4\textstyle\sum_i p_i^{3/2}\big)-1\right).
\end{aligned}
\]
The norm of the degree $\le d$ part of $f-\theta$ is at most $3^{d/2}$ times the smoothed norm. By (15), $|\E_0[(f-\theta)P]|\le\delta\|P\|_1$. The finite-dimensional Hahn--Banach theorem extends this functional to all functions with the same bound. Its representing function $Z$ has $\|Z\|_\infty\le\delta$. Thus
\[
                        D=(f-\theta-Z)/(1+\delta)
\]
has every claimed property. This proves Lemma 2.
\end{proof}

\medskip\noindent\textbf{Combining groups.}\ 
Partition some of the blocks into $g$ groups and apply the lemma separately to get $D_i,f_i,\theta_i$ now indexed by group. Change the sign law by either density
\[
                              1\ \pm\ \prod_{i=1}^g D_i.          \tag{16}
\]
Each lies in $[0,2]$ and integrates to one. If $k<g(d+1)$, a monomial of degree at most $k$ touches at most $d$ signs in some group. Its integral against the product vanishes. Thus any $k$ signs have exactly their original distribution, including when outside signs are among them.

If the groups cover all relevant blocks, the change in the probability of no bad block is exactly $\pm\prod_i\E_0[f_iD_i]$. With independent outside blocks this is multiplied by their probability of success. All assertions remain valid after conditioning on external data that specify the blocks and the groups, as long as the original signs are conditionally independent and fair.

\subsection{The paired-label coupon construction}\label{sec:coupon}
Under independent draws partition the alphabet into $\lfloor n/2\rfloor$ pairs and, for odd $n$, one singleton. Expose which pair or singleton each of the $T$ draws visits. For $n=2^h$ pair words with the same first $h-1$ signs. The remaining choices inside the pairs are independent fair signs.

Write $S_y$ for the number of visits to pair $y$ and $p_y=2^{1-S_y}$. When $S_y\ge1$, the pair misses one coupon exactly when its signs are constant, with probability $p_y$. An empty pair misses two coupons. The formula $p_y=2$ then still gives the conditional mean.

\medskip\noindent\textbf{Concentration after exposure.}\ 
For different pairs $y,z$, direct multinomial averaging gives
\[
 \E_0 p_y=2(1-1/n)^T,\quad
 \E_0 p_y^2=4(1-3/(2n))^T,\quad
 \E_0 p_y p_z=4(1-2/n)^T\le \E_0p_y\,\E_0p_z.
\]
Thus $\sum p_y\to\lambda$ in mean square and $\E_0\sum p_y^2=O_x(n^{-1/2})$. In particular $\max_y p_y\le n^{-1/5}$ except with probability $O_x(n^{-1/10})$.

Divide the pairs deterministically into $g\le n^{1/100}$ groups of sizes differing by at most one. For each group $i$ let $\Lambda_i=\sum_{y\in i}p_y$. The group means are $(1+o(1))\lambda/g$ uniformly. The sum of their variances is $O_x(n^{-1/2})$. By Chebyshev and a union bound, with probability tending to one,
\[
           \max_y p_y\le n^{-1/5},\qquad
           \lambda/(2g)\le\Lambda_i\le 2\lambda/g\quad(1\le i\le g). \tag{17}
\]
Include in this good event that the singleton if present has been seen. Its failure probability is $O_x(1/n)$. Every pair in (17) is nonempty.

Use the original law on other exposures. On good ones apply (16) with a bad block meaning a constant pair, and $d=\lfloor L/100\rfloor$. Use independent draws after $T$.

On (17), $\sum_{y\in i} p_y^{3/2}\le n^{-1/10}\Lambda_i$. Lemma 2 gives
$\delta_i=O_x(n^{-1/20+(3/200)\log 3})=o(n^{-1/100})$. Also
\[
        e^{-4\lambda/g}\le \theta_i=\prod_{y\in i}(1-p_y)
                    \le e^{-\lambda/(2g)}.
\]
Thus $\E_0[f_iD_i]\ge c_x/g$ uniformly for large $n$. Choose $g=\lfloor k/(d+1)\rfloor+1$. If $k/L\le n^{1/250}$ then $g\le n^{1/100}$ eventually. The probability of coverage changes by at least $(1-o(1))(c_x/g)^g$, proving the lower bound in (10). For any subsequence with $k/L$ bounded we may instead use a single fixed $g$ large enough. This proves necessity in Theorem D.

The new sources are $k$-wise uniform because the conditional joint sign probabilities on every such set are unchanged, and the exposed sequence retains its original law. Adaptive observations work as well. Each completed transcript fixes at most $k$ signs once the external data and any random seed are fixed.

\medskip\noindent\textbf{The actual limit for fixed group count.}\ 
Under the independent reference, conditional on the exposure let $Z_i$ count missing coupons in group $i$. Its generating function is $G_i(s)=\prod_{y\in i}(1+(s-1)p_y)$ on good exposures. For fixed $g$, $\Lambda_i\to\lambda/g$ in probability, so $G_i(s)\to e^{(s-1)\lambda/g}$ and $\theta_i\to\theta=e^{-\lambda/g}$. Since $\E_0[s^{Z_i}f_i]=\theta_i$, (13) and group independence give, for $0\le s\le1$,
\[
   \lim\E_\pm s^U=e^{\lambda(s-1)}
                  \ \pm\ \big[\theta(1-e^{\lambda(s-1)/g})\big]^g. \tag{18}
\]
All conditional expressions used here are bounded, so averaging is justified. The change at zero is $\pm[\theta(1-\theta)]^g$. The first $g-1$ factorial moments still have the Poisson limits, since the correction vanishes to order $g$ at one and density at most two gives uniform integrability at every fixed order.

Let $L_j$ count the labels with exactly $j$ visits, so $L_0=U$. The alternatives in (18) have the same limits for the positive levels as the independent experiment. More precisely, for every fixed $j\ge1$ and fixed $u\ge0$,
\[
    \frac{L_j}{L^j}\ \xrightarrow{\PP}\ \frac{\lambda}{j!},\qquad
    Q_n(u):=\sum_{j\ge1} L_j (u/L)^j
                     \ \xrightarrow{\PP}\ \lambda(e^u-1).         \tag{19}
\]
For the reference law, with $(a)_j$ denoting a falling factorial,
\[
 \E_0 L_j=n\frac{(T)_j}{j!n^j}(1-1/n)^{T-j},\qquad
 \E_0(L_j)_2=(n)_2\frac{(T)_{2j}}{(j!)^2 n^{2j}}(1-2/n)^{T-2j}.
\]
After scaling, these yield mean-square convergence at positive levels. Also
\[
 \E_0 Q_n(u)=n\left[\left(1-\frac{1-u/L}{n}\right)^T
                     -(1-1/n)^T\right]\to\lambda(e^u-1).
\]
Since all summands are nonnegative and the limiting series has this sum, the tail beyond any fixed order is small in probability as that order increases. Density at most two transfers both conclusions to the alternatives.

\medskip\noindent\textbf{The whole coverage clock.}\ 
Take the construction at the fixed time parameter $x$. For $v\ge0$, condition on the $U$ missing labels. The next $\lfloor n(L+x+v)\rfloor-T$ independent draws hit all of them with probability tending to $(1-e^{-v})^U$ for each fixed $U$, by inclusion-exclusion. Tightness and (18) give the limiting coverage probability
\[
        e^{-\lambda e^{-v}}\ \pm\
                         [\theta(1-e^{-\lambda e^{-v}/g})]^g .
\]
For $v\le0$, coverage at the earlier time implies all $f_i=1$ at $T$. On that event the density is $1\pm(1-\theta)^g+o_{\PP_0}(1)$ by (13) and (17). The limit is $e^{-\lambda e^{-v}}[1\pm(1-\theta)^g]$. The formulas agree at zero.

\subsection{Optimal adaptive prediction on the final row}\label{sec:finalrow}
For this section use $n=2^h$ and the independent reference of Section~\ref{sec:coupon}. Give an observer the first $h-1$ rows for free. Allow up to $B$ adaptive queries of the remaining signs. The goal is to predict whether coverage has occurred. Write
\[
             \frac{\log_2 B-L}{\sqrt L}\to z\in[-\infty,\infty],
  \qquad a_z=\lambda\Phi(z),\qquad b_z=\lambda-a_z.
\]
The two logarithm bases matter. The central budget is $2^L=n^{\log 2}$.

\begin{thmlet}\label{thm:E}
The minimum possible error probability for prediction tends to
\[
             e^{-a_z}\min\{e^{-b_z},1-e^{-b_z}\}.                 \tag{20}
\]
For the two fixed-$g$ alternatives (16) on the same table, the supremum of total variation between the two transcript laws tends to
\[
                    [2e^{-\lambda/g}(1-e^{-a_z/g})]^g.           \tag{21}
\]
In particular the alternatives can have different full coverage limits while their transcript laws agree asymptotically at all budgets $B\le n^{\log 2-\eps}$ for fixed $\eps>0$.
\end{thmlet}

\medskip\noindent\textbf{The pairs that matter.}\ 
For fixed $t$ let $w_t=\lfloor L+t\sqrt L\rfloor$. For a single pair, exponential weighting of its $\Bin(T,2/n)$ size gives the exact identity
\[
 \E_0[p_y\ind_{\{S_y\le w_t\}}]
   =2(1-1/n)^T\PP\big(\Bin(T,1/(n-1))\le w_t\big).              \tag{22}
\]
The binomial mean and variance are $L+O_x(1)$. Within each fixed group, the sum of these weights tends to $a_t/g$ in probability by the central limit theorem and concentration. Indeed the truncated weights decrease in the size. Conditional on $S_y=s$, a different size has law $\Bin(T-s,2/(n-2))$ for $n>2$. Its conditional expected truncated weight increases with $s$, so the covariance is nonpositive. The sum of the second moments is still $O_x(n^{-1/2})$. The complementary weights total $b_t/g+o_{\PP_0}(1)$ by Section~\ref{sec:coupon}.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
First reveal every sign in pairs of size at most $w_t$. Call these pairs small. Given the prefix, the chance of no small failure in each group tends in probability to $e^{-a_t/g}$ by (22) and the vanishing sum of squares. For its larger pairs the corresponding probability tends to $e^{-b_t/g}$. Small and large failures use disjoint signs. If a small pair fails, coverage is impossible. Otherwise choose the more probable outcome for the large pairs. This proves (20) for this disclosure with $t$ in place of $z$.

For (21) the total variation on any transcript $\calF$ is $\E_0|\E_0[H\mid\calF]|$, where $H$ is the product in (16), taken as zero off the good exposures. By (13) we may replace $H$ in $L^1$ by $\prod_i(f_i-\theta)$ with $\theta=e^{-\lambda/g}$. For the small-pair disclosure, each conditional factor is asymptotically $e^{-b_t/g}\ind_{\{\text{group }i\text{ has no small failure}\}}-\theta$. Its mean absolute value tends to $2\theta(1-e^{-a_t/g})$. Conditional independence across groups and boundedness give the product in (21).

\medskip\noindent\textbf{Comparing with a query budget.}\ 
Take finite $z$ and $\eps>0$. All pairs of size at most $w_{z-\eps}$ can be inspected with probability tending to one. Indeed their expected number is $O_x(2^{w_{z-\eps}})$ by (22), since each has weight at least $2^{1-w_{z-\eps}}$. Even multiplying by $w_{z-\eps}$ gives $o(B)$. On exceeding budget use any fixed output.

Conversely, give all pairs of size at most $w_{z+\eps}$ for free. Before the first query in a new larger pair its failure probability under the reference is at most $2^{-w_{z+\eps}}$. The chance of touching any failing larger pair is at most $B2^{-w_{z+\eps}}=o(1)$. After the transcript, resample every touched larger pair afresh. Conditional on the transcript, these fresh signs together with untouched larger pairs have the original product law. The chance a resampled pair fails is again $o(1)$ in total. Thus the group success indicators change with probability $o(1)$, and after resampling convey only the information of the free disclosure. This bounds both the gain in prediction and the gain in transcript distance by $o(1)$ beyond that disclosure. Send $\eps\downarrow0$, using monotonicity for infinite $z$.
\end{proof}

\subsection{An exact criterion for an arbitrary prefix}\label{sec:prefix}
Fix any sequence of deterministic prefixes of $h-1$ rows, including realized prime prefixes. Pair $i$ receives $S_i$ positions. Ask when \emph{every} $k$-wise uniform assignment of the final signs forces a Poisson count of missing labels. The actual last prime need not have this property of its signs.

For a nonempty pair set $p_i=2^{1-S_i}$. Let $\alpha_k(s)$ be the largest possible probability of constant signs on a block of size $s$ under $k$-wise uniform signs. It is the value of the following finite linear program, with $(v)_0=1$:
\[
 \max(q_0+q_s),\quad q_j\ge0,\quad
 \sum_{j=0}^s q_j(j)_r=(s)_r2^{-r}
                  \quad(0\le r\le\min(k,s)).
\]
Permuting signs uniformly within the block reduces to the distribution $q_j$ of the number of plus signs. The constraints give every all-plus probability of the required orders, hence every sign pattern by inclusion-exclusion. If $s\le k$ then $\alpha_k(s)=2^{1-s}$.

\begin{thmlet}\label{thm:F}
For fixed $0<\lambda<\infty$ the universal Poisson conclusion holds precisely under the following conditions.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}
\item Eventually all pairs are nonempty, $\max_i p_i\to0$, and $\sum_i p_i\to\lambda$.
\item For every fixed $\eps>0$,
\[
                 \sum_{i:S_i>\eps k}\alpha_k(S_i)\longrightarrow0.       \tag{23}
\]
\end{enumerate}
\end{thmlet}

\begin{proof}
\emph{Sufficiency.}
Fix an integer $r\ge1$ and retain pairs of sizes at most $k/r$. The chance of any omitted failure is $o(1)$ uniformly, by (23). Among retained pairs any $r$ blocks together involve at most $k$ signs, so their failure indicators have the same joint moments through order $r$ as independent Bernoulli variables of means $p_i$. A diagonal choice $r=r_h\to\infty$ sufficiently slowly makes the omitted bound tend to zero. The retained sums have all fixed factorial moments tending to $\lambda^j$ at order $j$ by condition 1 and (23). This proves sufficiency.

Any empty pair forces at least two missing labels, which rules out convergence to a Poisson law with positive mass at zero along that subsequence. With independent fair signs on the nonempty pairs the count is a sum of independent Bernoulli variables.

For such sums with means $u_i$, convergence to $\Pois(\lambda)$ forces $\sum u_i\to\lambda$ and $\max u_i\to0$. In fact the probability of zero tends to $e^{-\lambda}$ and the ratio of the probabilities of one and zero tends to $\lambda$. Hence
\[
   \sum_i -\log(1-u_i)\to\lambda,\qquad
   \sum_i u_i/(1-u_i)\to\lambda .
\]
The difference bounds $\sum_i u_i^2/2$ from above, giving the claims. Applying this also with independent blockwise maximizers of the linear program gives
\[
                    \sum_i(\alpha_k(S_i)-p_i)\to0.                \tag{24}
\]

\medskip\noindent\emph{Dependence between blocks.}
If (23) fails, there is a subsequence and $0<\eps<1$ on which the blocks $S_i>\eps k$ carry $p_i$-mass tending to $\eta>0$, by (24). Split those blocks into a fixed number $g$ of groups with masses tending to $\eta/g$. This is possible by crossing successive equal target sums since $\max p_i\to0$.

Use $d=\lfloor\eps k/100\rfloor$ and take $g>100/\eps$. Then $k<g(d+1)$. In each group $\delta$ in (13) tends to zero. Indeed $\sum p_i^{3/2}\le (\max p_i)^{1/2}\sum p_i$. For bounded $k$ this suffices, and for $k\to\infty$ the maximum on these blocks is at most $2^{1-\eps k}$, which beats $3^{3d/2}$ after taking the fourth root. Subsequences cover all cases.

Use (16), keeping the remaining blocks independent. The probability of no failure increases in the limit by
\[
              e^{-(\lambda-\eta)}
              \big[e^{-\eta/g}(1-e^{-\eta/g})\big]^g>0 .
\]
This contradicts universality and proves necessity.
\end{proof}

Suppose $n=2^h$ and $T=\lfloor n(L+x)\rfloor$. For $k-\log_2 n\to+\infty$, the total of $\alpha_k(S_i)$ over blocks of size greater than $k$ is $o(1)$, since each is bounded by $2^{1-k}$ by observing the first $k$ signs. Under condition 1 of Theorem F, condition 2 is then just
\[
              \sum_{S_i>\eps k}2^{1-S_i}\to0
                       \qquad\text{for every fixed }\eps>0.
\]
At the opposite extreme there is a uniform obstruction independent of the way the prefix was obtained.

\begin{corollary}\label{cor:prefix}
For every prefix and $k=o(h)$ there is a $k$-wise uniform assignment of final signs for which the missing count is at least $n^{1-o(1)}$ with probability tending to one. The bound is uniform over all prefixes.
\end{corollary}

\begin{proof}
At least $n/4$ of the $n/2$ pairs have size at most $5L$ eventually by the total visit budget. For a block of size $w\le5L$, the vector of all nonconstant sign monomials through degree $k$ has zero in the convex hull of its evaluations, by uniform averaging. Carath\'eodory's theorem gives a law with the same zero averages on at most
\[
                    D_w=\sum_{j=0}^{\min(w,k)}\binom wj
\]
sign configurations. Flip fixed coordinates to send its largest atom to the all-plus configuration. This preserves $k$-wise uniformity and gives a constant block with probability at least $1/D_w$. For $w=0$ the pair is already missing.

Uniformly, $D_w\le\sum_{j=0}^k\binom{\lceil5L\rceil}j=\exp(o(L))$ by the usual binomial bound $(e\lceil5L\rceil/k)^k$. Use independent laws across blocks. The sum of the failure indicators on the small blocks has mean at least $(n/4)\exp(-o(L))$ and variance at most its mean. Chebyshev proves the claim.
\end{proof}

For an actual fixed prefix of row primes, the last prime has only $P-h+1$ choices. Jointly uniform signs on $k$ fixed positions alone would require at least $2^k$ choices. This rules out applying exact independence at order comparable to $h$ in the polynomial pool regime.

\subsection{Matching bounds for the Tribes function}\label{sec:tribes}
Partition $m2^m$ independent bits into $2^m$ disjoint blocks of size $m$. Let $W$ count the all-one blocks. The Tribes function is $\ind_{\{W>0\}}$. Benjamini, Gurel-Gurevich, and Peled~\cite{BGP} give the sufficiency of $k/m\to\infty$ at bias $1/2$ and a factorial upper estimate in their Theorems 12 and 13. The bounded changes above give the following matching order for the logarithm of the error.

\begin{corollary}\label{cor:tribes}
Uniformly over $k$-wise fair laws, the probability of no all-one block tends to $e^{-1}$ exactly when $k/m\to\infty$. Write $r=k/m$. For $r$ sufficiently large and $r\le e^{m/250}$, the supremum $D_m(k)$ of the absolute difference from the finite independent probability satisfies
\[
                  e^{-Cr\log r}\le D_m(k)\le e^{-cr\log r}.
\]
The lower bound holds with density bounded by two.
\end{corollary}

\begin{proof}
At $q=\lfloor k/m\rfloor$ the first $q$ joint inclusion sums of the bad blocks are exact. Thus Bonferroni gives an upper bound $\binom{2^m}{q}2^{-mq}\le1/q!$ if $1\le q\le 2^m$. At full independence the error is zero. This also proves Poisson convergence of the count as $r\to\infty$ by fixed factorial moments.

For the converse use $d=\lfloor m/100\rfloor$ and $g=\lfloor k/(d+1)\rfloor+1$, splitting the blocks into nearly equal groups. A single block has probability $2^{-m}$ of being all ones. The mass in each group is $(1+o(1))/g$, and (13) gives
\[
                   \delta_i=O(3^{3m/200}2^{-m/4})=o(1/g)
\]
in the stated range. Formula (16) changes the probability of no bad block by at least $(c'/g)^g$. For bounded $r$ choose a fixed sufficiently large $g$, proving necessity as well.
\end{proof}

This corollary concerns a specific disjoint-block function. It gives no general lower bound for each individual Boolean function of a given circuit depth.

\section{Back to the prime table}\label{sec:part3}
\subsection{Recovering the endpoint from positive deletion rates}\label{sec:deletion}
Use the original counts $L_j$ of labels with $j$ visits. For $0<s<1$, $u\ge0$, $u<L$, define a statistic of the counts
\[
 F_n(u,s)=s^U\prod_{j\ge1}\big(1-(1-s)(u/L)^j\big)^{L_j},
 \qquad Q_n(u)=\sum_{j\ge1}L_j(u/L)^j.
\]
This is the conditional probability generating function of the number missing if each column were independently deleted with probability $u/L$. The expression can be evaluated directly on an unchanged panel.

\begin{thmlet}\label{thm:G}
Fix $b>0$. Suppose for each $s\in(0,1)$ that
\[
          \E F_n(u,s)\longrightarrow \exp[-(1-s)\lambda e^u]       \tag{25}
\]
at $u=b$ and at all $u$ in a set with an accumulation point inside $(0,b)$. Then $U\Rightarrow\Pois(\lambda)$. No moment assumptions on $U$ or the visit levels are required. The set of interior tests may be bounded away from zero.
\end{thmlet}

\begin{proof}
\emph{A uniform estimate.}
Put $t=1-s$. For $0\le u\le b<L/2$,
\[
  0\le s^U e^{-tQ_n(u)}-F_n(u,s)\le 2b/L.                       \tag{26}
\]
Indeed $0\le-\log(1-v)-v\le2v^2$ for $0\le v\le1/2$. The total log error is at most $2t^2(b/L)Q_n(u)$. Use $1-e^{-w}\le w$ and $tQ_ne^{-tQ_n}\le1$.

Since $F_n(b,s)\le e^{-t(U+Q_n(b))}$ we have
\[
 \PP(U+Q_n(b)>K)\le
                      \frac{1-\E F_n(b,s)}{1-e^{-tK}} .
\]
First take a limit superior, then $K\to\infty$ and finally $t\downarrow0$. This gives tightness. Along any subsequence pass to joint convergence in distribution of
\[
             \big(U,Q_n(b),(L_j/L^j)_{j\ge1}\big)
                                  \Rightarrow (V,B,(A_j)_{j\ge1}).
\]
This uses coordinatewise tightness in the countable product, since $b^jL_j/L^j\le Q_n(b)$.

All limiting coordinates are nonnegative, $V$ is integer-valued, and $\sum_{j\ge1}A_j b^j\le B$ almost surely by finite partial sums. At $b$, equations (25)--(26) say
\[
                \E[s^V e^{-(1-s)B}]=e^{-(1-s)\lambda e^b}.
\]
Thus $V+Z$ has law $\Pois(\lambda e^b)$ where $Z$ is conditionally Poisson of mean $B$ given $(V,B)$. For every $c>0$ its moment at base $1+c$ yields
\[
       \E e^{cB}\le \E[(1+c)^V e^{cB}]=e^{c\lambda e^b}.
\]
Consequently $B\le\lambda e^b$ almost surely, by sending $c\to\infty$ in the exponential tail bound. This conclusion concerns the subsequential limit and uses no prior integrability of the original counts.

\medskip\noindent\emph{Continuation to zero.}
On $|u|<b$ the series $Q(u)=\sum_{j\ge1} A_j u^j$ converges absolutely and $|Q(u)|\le B$. For fixed $s\in(0,1)$ the function
\[
                     H_s(u)=\E[s^V e^{-(1-s)Q(u)}]
\]
is analytic there by bounded convergence on compact subsets, or by Morera's theorem. For real $0<u<b$ the tail of $Q_n(u)$ past level $D$ is at most $(u/b)^{D+1} Q_n(b)$. Tightness and the convergence of finite coordinate lists therefore give $\E F_n(u,s)\to H_s(u)$ along the subsequence by (26).

The identity theorem and the assumed accumulation point give $H_s(u)=\exp[-(1-s)\lambda e^u]$ on the disk. At zero this says $\E s^V=\exp[-(1-s)\lambda]$. Every subsequential limit is the required Poisson law.
\end{proof}

\begin{remark}[One-rate alternative]
At a single fixed $u>0$, (25) for all $s$ suffices if $Q_n(u)\to\lambda(e^u-1)$ in probability. Equation (26) factors out a deterministic limit. To certify this concentration it is enough to check $\E e^{-jQ_n(u)}\to e^{-j\lambda(e^u-1)}$ for $j=1,2$, by the variance identity.
\end{remark}

\subsection{Residual uncertainty for the genuine last prime}\label{sec:lastprime}
Return to the prime model of Section~\ref{sec:part1}. Reveal the identities of the first $h-1$ row primes, denoted by $R^-$. Among the $K=P-h+1$ remaining primes let $c$ be the fraction that would yield full coverage in the last row. Sample $s$ positions $J$ as in Part I and let $C$ be the conditional probability of coverage given $R^-$, $J$ and the final signs at those positions. Thus $C$ is just the fraction of successful primes in the observed label class.

\begin{thmlet}\label{thm:H}
Uniformly in the prefix $R^-$ and $1\le s\le T$, with $M=2^s$,
\[
  \E[(C-c)^2\mid R^-]
     =(1+o(1))\,\rho_K\,c(1-c),\quad
  \rho_K=\frac{M(1-(1-1/M)^K)-1}{K-1}.                 \tag{27}
\]
If $M/K\to u\in(0,\infty)$ and $c\to c_0$ along a sequence of prefixes, then
\[
           C\Rightarrow\frac{I+A}{1+A+B},
\]
where $I,A,B$ are independent with respective laws $\mathrm{Bernoulli}(c_0)$, $\Pois(c_0/u)$ and $\Pois((1-c_0)/u)$.
\end{thmlet}

\begin{proof}
Take the indicator of success as a function on the remaining pool, centered by $c$. The left side of (27) is its quadratic form against the mean projection in Section~\ref{sec:proofB}. The proof of (5) holds uniformly on the remaining pool by Lemma 1, replacing $P$ by $K\sim P$. The squared norm is $c(1-c)$, giving the relative estimate even for very small positive variance. For larger $s$ use the same monotonicity argument as in Section~\ref{sec:proofB}. At $c=0,1$ both sides vanish.

Fix the actual final prime and expose its label. Count the other primes sharing its label, separately for successes and failures. Joint factorial moments of orders $i,j$ are the falling factorials of the available class sizes times $M^{-(i+j)}+O_D(P^{-D})$, using Lemma 1 for the fixed primes and choosing $D$ arbitrarily large. This estimate also holds given a particular label, by division by its probability. Uniformity in the actual prime gives the stated independent Poisson limits and independence from its success indicator.
\end{proof}

At $2^s\sim K$ the observed signs explain a fraction $1-e^{-1}$ of the remaining variance of the \emph{actual coverage indicator}. This describes the fraction conditional on the prefix, whenever the remaining variance is positive. For $s-\log_2 K\to+\infty$ the fraction tends to one. In contrast, with independent signs and a random independent prefix, Theorem E places the transition for learning the failures on the scale $2^{\log n+O(\sqrt{\log n})}$ individual signs.

\medskip\noindent\textbf{An exact equation on the prime pool.}\ 
For a prefix let $I_y$ be the positions of its word $y$ and $E$ the number of empty prefix cells. For each unused prime $p$ define
\[
 H(p)=2E+\sum_{y:I_y\ne\varnothing}
             \ind_{\{(\ell_j/p)\ \mathrm{is\ constant\ over}\ j\in I_y\}}.
\]
Every empty cell misses two children. Every nonempty cell with constant signs misses one. Hence $U=H(p_h)$, and the precise remaining estimate at fixed $x$ is
\[
   \E_{R^-}\frac1K\sum_{p\ \mathrm{unused}} s^{H(p)}
                    \ \longrightarrow\  \exp[-(1-s)e^{-x}]
                       \qquad(0<s<1).                             \tag{28}
\]
At $s=0$, with $0^0=1$, the left side is $\E_{R^-}c$. Equation (27) determines how accurately a few signs predict the outcome around this unknown center. It does not evaluate the center.

\medskip\noindent\textbf{How the earlier comparisons enter.}\ 
For any preassigned constant $C$, perfect agreement on all samples of up to $C\log n$ positions leaves room for the alternatives of Theorem D. Equation (19) shows that the normalized positive levels alone leave the same ambiguity. A sufficient way to close (28) would be the bounded averages (25) over the actual prime panels. In the perturbed examples these averages retain the wrong factor from (18), by (19) and (26). They see precisely the difference that the simpler tests can miss.

Neither a proof of (25) in this regime nor a counterexample to (28) for Legendre signs follows from these calculations.

\section{Finite verification}\label{sec:finite}
\subsection{An exhaustive experiment with prime rows}
Take $h=4$, $Y=64$, $x=0$. There are $P=13$ pool primes, $n=16$ words and $T=44$ columns ending at $\ell_T=5393$. Among all $\binom{13}4=715$ panels, the counts with $0,1,2,3$ holes are respectively $282,316,101,16$. All signs were computed by testing membership among the nonzero squares and checked by Euler's criterion.

\medskip\noindent\textbf{Observing the full sample.}\ 
For each $s$, the table averages over all $\binom{44}s$ index sets. The first numerical column measures the distance in (1). The next gives the fraction of variance explained for the event of complete coverage. The last column is the probability that the observed matrix determines a unique ordered panel.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$s$ & Samples & Mean TV & Explained fraction & Unique panel \\
\midrule
1 & 44      & 0.216024 & 0.011411 & 0.000000 \\
2 & 946     & 0.413036 & 0.054003 & 0.000000 \\
3 & 13\,244 & 0.680908 & 0.175740 & 0.000953 \\
\bottomrule
\end{tabular}
\end{center}
For each position set the program groups panels by the sorted list of their labels. Both observation laws are exchangeable in the row order, and coverage is invariant. Thus sorting preserves the distance and the conditional coverage statistic. For an ordered observation each matching unordered panel contributes the product of the factorials of label multiplicities.

\medskip\noindent\textbf{Observing only the final row after disclosure.}\ 
Here the program uses every one of the $\binom{13}3=286$ prefixes and all ten remaining primes. The measured column divides the mean of the left side in (27) by the mean of $c(1-c)$. The last column is the benchmark from the independent assignment of labels in (4), evaluated at $K=10$.
\begin{center}\small
\begin{tabular}{rrr}
\toprule
$s$ & Measured fraction & $\rho_{10}$ \\
\midrule
1 & 0.113199 & 0.110894\\
2 & 0.311912 & 0.308305\\
3 & 0.545730 & 0.543933\\
\bottomrule
\end{tabular}
\end{center}
The finite values are exact rational sums rounded here. They are checks of the calculations at small sizes, with no error estimate inferred for larger $h$.

\subsection{A rational example of the perturbed law}
Take $n=4$, $T=12$, two pairs, one group per pair. For a block of $w\ge4$ signs, let $f$ indicate that both signs appear and put $p=2^{1-w}$. If $j$ signs are positive set
\[
 R_w(j)= f-(1-p)+\frac{p}{2}\big((2j-w)^2-w\big),
 \qquad D_w(j)=\frac{R_w(j)}{\max(1,\max_t|R_w(t)|)}.
\]
Use $D_w=0$ for smaller blocks. For every distinct pair of sign coordinates the coefficient of their product in $f$ is $-p$. All singleton coefficients vanish. The last term of $R_w$ adds $p$ times the sum over unordered coordinate pairs, cancelling every second-degree coefficient. The mean is also zero.

\begin{remark}[Exact check]
With the two densities $1\pm D_{w_1}D_{w_2}$, all distributions on five or fewer positions are unchanged. The probability of covering all four labels is
\[
             \frac{1834503}{2097152}\ \pm\ \frac{333597}{2147483648}.
\]
Thus even a bounded perturbation preserving every five-position distribution can move the zero probability in opposite directions.
\end{remark}

\medskip\noindent\textbf{How the arithmetic was checked.}\ 
The script verifies the low-degree cancellation by direct enumeration of signs in each possible block size. It checks $1{,}134$ conditional classes of specified signs and $1{,}364$ ordered strings on one through five positions. Position symmetry allows one representative choice of the observed indices for each length.

The final count distribution is summed over both pair sizes and the two counts of positive signs, with exact multinomial weights. The two distributions average to the independent one. The script also compares the expression in Section~\ref{sec:deletion} with direct enumeration of all deletion subsets on four small count profiles, at two deletion rates and three generating-function arguments.

The finite example uses an explicit subtraction of low-degree coefficients. For growing sizes that subtraction need not be uniformly small. Lemma 2 gives the different uniform bound needed for the asymptotic construction.

\section*{Sources, Reproduction, and AI-Assistance Disclosure}
The only prime-distribution input to Section~\ref{sec:part1} and Theorem~\ref{thm:H} is the classical Siegel--Walfisz theorem~\cite[Corollary~11.21]{MV}. The Tribes comparison in Section~\ref{sec:tribes} matches the parameters of Benjamini, Gurel-Gurevich, and Peled~\cite[Theorems~12--13]{BGP}, and Section~\ref{sec:lem2} uses standard hypercontractivity and duality arguments related to~\cite{DFTW}. The companion verification archive contains the Python scripts \texttt{prime\_check.py} and \texttt{coupon\_check.py}, expected outputs, and checksums verifying the finite calculations in Section~\ref{sec:finite}; these finite checks do not certify~(28) or the asymptotic prime-table limit.

\medskip\noindent\textbf{AI-Assistance Disclosure.}\ Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}